\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,allcolors=black,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Scaling Exponents of Binary Polar Codes under Successive Cancellation},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Finite-length scaling for the Arikan transform and large binary kernels},
  pdfkeywords={polar codes, scaling exponent, channel polarization, successive cancellation}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F_2}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Pe}{P_{\mathrm e}}
\newcommand{\Pb}{P_{\mathrm{block}}}
\newcommand{\bms}{\mathcal W}
\newcommand{\Ar}{Ar{\i}kan}
\newcommand{\mumin}{\mu_0}
\newcommand{\musu}{\mu^{\Sigma}_e}
\newcommand{\id}[1]{\texttt{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\DeclareMathOperator{\Bin}{Bin}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\atanh}{atanh}
\allowdisplaybreaks[1]
\title{Scaling Exponents of Binary Polar Codes\\under Successive Cancellation}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
  \and Peiwei Wu}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
The scaling exponent of a binary polar code measures how quickly
its best rate approaches capacity at a fixed block error target.
Under ordinary successive cancellation, we minimize the worst-channel
exponent over invertible binary matrices of order $\ell$, each repeated
in a fixed bit order at every node. As $\ell$ grows, the optimum is
\[
 \frac{\ln\ell}{\tfrac12\ln\ell-\ln G}
       +O\!\left(\ell^{-1/4}\sqrt{\ln\ell}\right),
 \qquad G=\int_{\R}\sqrt{\Phi(t)(1-\Phi(t))}\,dt ,
\]
where $\Phi$ is the standard normal distribution function. The first
correction to two is $4\ln G/\ln\ell$. We take the depth to infinity
before increasing the order. The bounds hold for every fixed target
$e\in(0,1)$ on nontrivial binary-input memoryless symmetric channels.
One matrix per order suffices for this entire class, with information
sets chosen for each channel. For the converse, binomial tails majorize
the decreasing rearrangement of the child entropies. For achievability,
the standard deviation of the word's posterior surprisal determines
the transition width at fixed interior entropy. Conditioning on the capped integer part of that surprisal
bounds the total excess varentropy of the children. For \Ar's original
transform, exact integer certificates give $3.62674275<\mu_e<4.23947$
throughout the class and $3.62674275<\mu_e<3.62674322$ on binary
erasure channels.
\end{abstract}

\section{Introduction}

At blocklength $N$, how much rate does successive cancellation (SC)
cost if we repeat one kernel throughout the code? Even for \Ar's
two-bit transform \cite{Arikan}, predicting the next step from a
single measure of reliability can fail. An erasure channel with
erasure probability $3/5$ and a binary symmetric channel with crossover
probability $1/10$ both have Bhattacharyya parameter $3/5$. After the
parity step their parameters are $21/25$ and $3\sqrt{41}/25$.

We first relate one step of polarization to the rate under SC.
For the binary transform we track two posterior moments. For large
kernels we ask how many decisions lie in the transition from nearly
uniform bits to nearly determined ones.

\subsection{Model and exponent}

Let $\bms$ be the class of binary-input memoryless output-symmetric (BMS)
channels $W$ with $0<I(W)<1$, where $I(W)$ is the mutual information
under uniform input, hence the capacity. We allow arbitrary output
alphabets, with output symmetry implemented by a measurable involution
exchanging the two output laws. For an ordered matrix $A\in\GL_\ell(\F)$, $\ell\ge2$, take a
column $X$ of $\ell$ independent fair bits, send them through independent
copies of $W$, and write $Y$ for the outputs. The ordered bits are $U=AX$.
The $i$th channel $W_i$ has input $U_i$ and output $(U_{<i},Y)$.
Equivalently the encoder is $A^{-1}$ on columns and $A^{-T}$ on rows.
Repeating this same ordered matrix at every node gives $N=\ell^n$
synthesized channels at depth $n$.

For fixed $A,W$ and target $e$, choose an information set $\mathcal I$
at each depth. It may depend on $W,n,e$. Messages are uniform and
frozen values are prescribed. SC inserts the frozen values in
order and decides each information bit using the previous decisions,
averaging uniformly over all later bits, with independent fair ties. Write
$R_n(e)$ for the largest rate $|\mathcal I|/N$ with $\Pb\le e$, where
$0<e<1$. Define
\begin{equation}\label{eq:def}
 \begin{aligned}
 \mu_e(A,W)&=\inf\bigl\{u>0:\ I(W)-R_n(e)\le C N^{-1/u}
                  \text{ for all sufficiently large }n\bigr\},\\
 \mumin(A,W)&=\lim_{e\downarrow0}\mu_e(A,W).
 \end{aligned}
\end{equation}
The gap in \eqref{eq:def} is signed and the inequality is one-sided.
The constant $C>0$ and the starting depth may depend on $u,A,W,e$.
An empty infimum is infinite. As $e$ increases, $R_n(e)$ is
nondecreasing, so $\mu_e$ is nonincreasing in $e$ and the limit exists in
the extended reals. A factor $N^{o(1)}$ in an upper bound is absorbed
by any larger $u$. Thus the infimum need not be attained, and the
definition assumes no exact power law.

Write $\Pe(V)$ for the uniform-input probability of error of the optimal
bit decision on $V$. Let $\musu$ denote the exponent obtained by replacing
the block constraint in \eqref{eq:def} with
$\sum_{i\in\mathcal I}\Pe(W^{(n)}_i)\le e$, where $W^{(n)}_i$ denotes
the $i$th leaf channel with the true prefix revealed. Throughout, entropies
and information content are in bits, $\log$ has base two, and $\ln$ is the
natural logarithm.

\subsection{Results}

For $0<\lambda<1$ the function $d_\ell(\lambda)=-\ln\ell/\ln\lambda$
is increasing and $\lambda^n=N^{-1/d_\ell(\lambda)}$. Terminating
decimals in our bounds denote exact rationals.

\begin{theorem}[The binary transform]\label{thm:binary}
Let $U_1=X_1+X_2$ and $U_2=X_2$ over $\F$. For every $W\in\bms$
and every fixed $0<e<1$,
\[
 3.62674275<d_2(0.826032523)\le\mu_e(A,W)
          \le d_2(0.84916749)<4.23947 .
\]
For every nontrivial binary erasure channel (BEC),
\[
 d_2(0.826032523)\le\mu_e(A,W)\le d_2(0.826032543)<3.62674322 .
\]
The same bounds hold for $\mumin$ and $\musu$.
\end{theorem}

The outer endpoints for the BEC differ by $4.7\cdot10^{-7}$.
To describe the effect of increasing the kernel order, define
\begin{equation}\label{eq:G}
 G=\int_{\R}\sqrt{\Phi(t)(1-\Phi(t))}\,dt .
\end{equation}
Here $\Phi$ is the standard normal distribution function. The Gaussian
tail bound gives finiteness. For independent standard normals $Z_1,Z_2$,
integration between the two samples gives
$\int_{\R}\Phi(t)(1-\Phi(t))\,dt=\E|Z_1-Z_2|/2=1/\sqrt\pi$.
Since $\sqrt{x(1-x)}\ge 2x(1-x)$, we have $G\ge 2/\sqrt\pi>1$.
This strict inequality will separate the converse from fluctuations
of order $N^{-1/2}$.

\begin{theorem}[Large fixed kernels]\label{thm:large}
There is an absolute $C>0$ such that for all sufficiently large
integers $\ell$, writing $\delta_\ell=C\ell^{-1/4}(\ln\ell)^{3/2}$, we have
\[
 d_\ell\!\left(\frac{G-\delta_\ell}{\sqrt\ell}\right)
  \le \mu_e(A,W),\qquad
 \mu_e(A_\ell,W)
  \le d_\ell\!\left(\frac{G+\delta_\ell}{\sqrt\ell}\right).
\]
The first inequality holds for every $A\in\GL_\ell(\F)$. A single
$A_\ell\in\GL_\ell(\F)$ satisfies the second. Both assertions hold
for every $W\in\bms$ and every fixed $0<e<1$, also with $\mumin$ or
$\musu$ in place of $\mu_e$. In fact a uniformly random $A_\ell$ works
with probability at least $1-2\ell(\ell+1)/\ell^4$.

In particular,
\begin{equation}\label{eq:minimax}
 \begin{aligned}
 \inf_{A\in\GL_\ell(\F)}\sup_{W\in\bms}\mu_e(A,W)
 &=\frac{\ln\ell}{\tfrac12\ln\ell-\ln G}
      +O\!\left(\ell^{-1/4}\sqrt{\ln\ell}\right)\\
 &=2+\frac{4\ln G}{\ln\ell}
      +O\!\left((\ln\ell)^{-2}\right).
 \end{aligned}
\end{equation}
The same estimates hold for the infimum at each fixed $W\in\bms$,
and in both formulations for $\mumin$ and $\musu$.
\end{theorem}

In \eqref{eq:minimax} we take $n\to\infty$ for fixed $A,W,e$,
take the worst exponent over $W$, then minimize over ordered
matrices. Only then does $\ell$ grow. The upper bound uses one
$A_\ell$ for every $W$ and $e$. Information sets, starting depths
and rate prefactors may vary. The choice of matrix matters even for
the existence of a finite exponent. With $A$ the identity, $k$
selected bits have success probability $(1-\Pe(W))^k$, so any fixed
target below one forces $k=O_{W,e}(1)$ and $\mu_e(A,W)=\infty$.

\subsection{Relation to earlier bounds}

Guruswami and Xia \cite{GX} obtain block error at most $2^{-N^{0.49}}$
for a gap of at most $\epsilon$ at all power-of-two lengths above a
polynomial in $1/\epsilon$. In the converse direction, Hassani,
Alishahi and Urbanke \cite{HAU} give a lower exponent of $3.579$
when the \emph{sum} of bit error probabilities is below a positive
threshold depending on capacity. Their erasure iteration suggests
$3.627$. A bound on the sum implies the same bound on block error.
Since the reverse implication can fail, this converse alone does
not cover the block error criterion.

For sufficiently small fixed SC block error targets, the manuscript
\cite{Stationary} compares each fixed channel's gap with the mean of
$I(1-I)$ at depth $n$, up to polynomial factors in $n$. Its stationary
variational formula concerns the logarithmic rate of the
\emph{supremum of the gaps} at each depth. In \eqref{eq:minimax} the
supremum is over fixed-channel exponents.

Eriksson \cite[Theorems~1, 2, 5 and~6]{Eriksson} shows that the erasure
iteration starting at $x(1-x)$ first loses concavity at depth 19.
A different concave function with factors $0.82603242$ and $0.82603265$
gives a BMS converse of $3.62674$ and a BEC upper bound of $3.62675$
for every fixed block error target. Our polygonal certificate compares
slopes at separated points and requires no concavity assumption.
For the passage from small to arbitrary fixed targets we use
Eriksson's likelihood and variance argument
\cite[pp.~10--11]{Eriksson}.

For achievability, Mondelli, Hassani and Urbanke \cite{MHU} bound the
exponent by $4.714$ on BMS channels and $3.639$ on the BEC. Wang, Lin,
Vardy and Gabrys \cite{WLVG} report $4.63$ from a numerical
optimization that distinguishes the preceding plus and minus steps.
This distinction matters. A function of the present Bhattacharyya
parameter $Z$ alone, required to contract in one step at every
channel, cannot yield an exponent below $4.69111$. Two moments of
the current posterior overlap suffice for our bound of $4.23947$.

For Reed--Solomon kernels on large-alphabet erasure channels,
Pfister and Urbanke \cite{PU} use the binomial-tail formula for
child erasure probabilities. Their Gaussian heuristic gives $m(1/2)=G$,
with integration against Lebesgue measure in \eqref{eq:G}. Here
the binomial tails majorize the child entropies of every ordered
binary kernel on every BMS channel. Controlling the comparison near
both endpoints gives a converse with the same constant.

On the BEC, a uniformly random invertible binary kernel, drawn once
and repeated, achieves $2+O(\ln\ln\ell/\ln\ell)$ with high probability
as $\ell$ grows \cite{FHMV}. Guruswami, Riazanov and Ye \cite{GRY}
on BMS channels and Wang and Duursma \cite{WD} on finite-alphabet
memoryless channels approach two with kernels chosen according to
the intermediate channel. Wang and Guruswami \cite{WG} give a tradeoff
on BMS channels.
For $2\le u\le3$, a choice among $O(\ell^{3/u-1})$ matrices suffices
for exponent $u+O(\ln\ln\ell/\ln\ell)$. For targets approaching
three from above they obtain a single matrix.

Mergen's preview \cite[pp.~5, 8]{Mergen} summarizes a bound of
$2+\epsilon$ for each binary symmetric channel and each $\epsilon>0$,
at a suitable order with one repeated matrix and ties resolved toward
zero. It also describes a simultaneous entropy contraction on
finite-output BMS channels. These estimates leave open the coefficient
of $1/\ln\ell$ for a repeated matrix at every sufficiently large order.

\subsection{Why the Gaussian constant appears twice}

On the BEC the posterior surprisal $-\log\Pr(X\mid Y)$ of the
realized input bit is zero or one, with mean $H=1-I(W)$ and variance
$H(1-H)$. On a general channel let $V$ be its variance over the
joint law of input and output. Averaging the variance conditional
on the output would give zero on the BEC. For fixed interior $H$
the transition for a typical large kernel has width $\sqrt{\ell V}$
around $\ell H$. Since $V$ can exceed $H(1-H)$, iteration with
$\sqrt{H(1-H)}$ alone would incur a channel-dependent factor.

Instead we use $\sqrt V$ with a small correction near the endpoints.
The capped integer part of the word surprisal gives a random cut in
the bit order. Averaged over its values, the entropy deficit before
the cut and the residual entropy after it total $O(\log\ell)$.
Forgetting the cut costs at most $\log(\ell+1)$ bits. This controls
the sum of the excesses $V(W_i)-H_i(1-H_i)$, so the same Gaussian
integral governs the sum of the child standard deviations.

Sections~\ref{sec:transfer} and~\ref{sec:maj} give the transfer and
comparison arguments. Sections~\ref{sec:one}--\ref{sec:cells} prove
Theorem~\ref{thm:binary} with the integer inequalities in
\id{verify.py}. Sections~\ref{sec:converse}--\ref{sec:central} prove
Theorem~\ref{thm:large} by estimating the entropy and varentropy profiles.

\section{One-step bounds and rate gaps}\label{sec:transfer}

\subsection{Posterior coordinates and error accounting}

For one fair input bit let $p$ be the smaller of the two posterior
probabilities. Write $d=1-2p$, $z=2\sqrt{p(1-p)}$, and let $h$ be the
binary entropy function with $0\log 0=0$. We use
\[
 H=H(W)=\E h(p)=1-I(W),\qquad Z=Z(W)=\E z,\qquad \Pe(W)=\E p.
\]
The posterior is defined using densities with respect to the sum of the
two output laws. Thus $Z$ is their Bhattacharyya coefficient, the integral
of the geometric mean of the densities. Symmetry and concavity make the
uniform input optimal. Given the output, a bit is a known bit plus
Bernoulli noise of parameter $p$. Independent uses have independent
posteriors conditional on their outputs.

We will use
\begin{equation}\label{eq:standard}
 \begin{gathered}
 Z^2\le \E z^2\le H\le Z,\qquad H\le h(\Pe(W)),\\
 \Pe(W)\le Z/2,\qquad \E d^2\le 2(\ln 2) I(W).
 \end{gathered}
\end{equation}
Indeed, integrating the series of $\atanh d$ gives
\[
 1-h((1-d)/2)=\frac1{\ln 2}
        \sum_{k\ge1}\frac{d^{2k}}{2k(2k-1)}.
\]
At $d=1$ the series follows by monotone convergence. Its coefficients
therefore sum to one. The first term gives the bias bound and the whole
sum is at most $d^2$. To see $h(p)\le z$, compare absolute
derivatives in $d$. Their ratio at $d=\tanh s$ is
$s/((\ln 2)\sinh s)$, decreasing through one. The functions agree at both
ends. Jensen's inequality and $2p\le z$ give the remaining assertions.

Let $TF(W)=\ell^{-1}\sum_i F(W_i)$. The chain rule and invertibility
give $TH=H$ and $TI=I$. Denote by $W_n^\star$ a uniformly chosen
depth-$n$ channel and abbreviate $F_n=F(W_n^\star)$. Each step combines
independent copies of its parent, so $\E F_n=T^nF(W)$. Indeed, in
the all-fair experiment $U=A^{\otimes n}X$ up to a permutation of
physical coordinates. Group the uses into independent blocks of
length $\ell$ and process the local bit indices in lexicographic
order. Inverting each earlier group recovers the true earlier bits
of every block. In each later group the invertible change of variables
preserves uniform averaging. Thus the current group sees independent
copies of its local bit channel, giving the recursion before any
frozen values are imposed.

Translating any transmitted word by a binary vector translates the
prefix and permutes the later words in the likelihood sums. The channel
involutions on the affected outputs preserve these comparisons, including
the law of fair ties. This proves symmetry of the bit channels and shows
that each genie error probability is the same conditional on any full
transmitted word. In particular, prescribed future frozen bits do not
alter it. Couple the actual and genie decisions using the same tie for
each bit. On a correct prefix the decisions agree. The first actual
error must be a genie error, and a genie error entails block failure at
that bit or earlier. Hence
\begin{equation}\label{eq:genie}
 \max_{i\in\mathcal I}\Pe(W_i^{(n)})\le\Pb
       \le\sum_{i\in\mathcal I}\Pe(W_i^{(n)}).
\end{equation}
Here the empty maximum is zero. The same coupling shows that the
\emph{joint} law of the genie error indicators is independent of the
transmitted word. A translation swaps decision labels at the shifted
positions, where we complement the corresponding fair tie coins.
Thus block success can also be evaluated with all bits fair and frozen
positions revealed when reached. Writing $H_i^{(n)}$ and $I_i^{(n)}$
for leaf quantities, we have
\begin{equation}\label{eq:account}
 I(W)-\frac{|\mathcal I|}{N}
 =\frac1N\sum_{i\notin\mathcal I} I_i^{(n)}
       -\frac1N\sum_{i\in\mathcal I} H_i^{(n)} .
\end{equation}
This identity uses conservation of entropy. In general $Z$ is not
conserved.

\subsection{Partial distances}

Let $C_0=\F^\ell$, $C_i=\ker A_{1:i}$, where $A_{1:i}$ consists of the
first $i$ rows, and set
\[
 D_i=\min_{v\in C_{i-1}\setminus C_i}|v|,\qquad
 D=\#\{i:D_i=1\},
\]
where $|v|$ is Hamming weight. The generator rows in the partial-distance
argument of \cite{KSU} are those of $A^{-T}$ here. Keeping the weight
of each difference before bounding the size of the coset gives
\begin{equation}\label{eq:distance}
 Z^{D_i}\le Z_i\le\sum_{v\in C_{i-1}\setminus C_i}Z^{|v|}
           \le 2^\ell Z^{D_i},\qquad Z_i=Z(W_i).
\end{equation}
For a fixed prefix the two bit laws are equal-weight mixtures over two
cosets of $C_i$. Pair their words by a difference attaining $D_i$.
Cauchy--Schwarz bounds the overlap below by the mean of the paired
overlaps. For an upper bound replace the square root
of the product of the two sums by the sum of all cross square roots.
Each difference occurs $|C_i|$ times, canceling the normalization.
Independence gives overlap $Z^{|v|}$ for difference $v$.

In particular the children of an interior channel remain interior.
The lower bound in \eqref{eq:distance} excludes a perfect child. Even
without the prefix, each nonzero row has posterior bias equal to
a product of independent signed biases. It is nonzero with positive
probability, so $I(U_i;Y)>0$.

Every unit vector occurs in exactly one such difference set, at the
first nonzero entry of its column of $A$. Thus $D\ge1$.
The next upper bound requires few distance-one children.
Our converse also applies to lower triangular $A$, for which $D=\ell$.

\subsection{Upper and lower transfer bounds}

We work on any class closed under the transform. A compact interior
interval means a closed subinterval of $0<Z<1$. A contraction
controls the mass in such intervals but can miss reliable channels
whose $Z$ is still too large for the block error budget. A truncated
inverse power of $-\ln Z$ controls this remaining contribution.

\begin{lemma}[Upper transfer]\label{lem:upper}
Suppose $D/\ell<\lambda<1$ and a bounded nonnegative function $F$
satisfies $TF\le\lambda F$. Assume $F$ is bounded below by a positive
constant on each compact interior interval and $I\le CF$ near $Z=1$.
For some $s>0$ the rate gap at any fixed target under either criterion
is at most $C_W(1+n)^s\lambda^n$ eventually. In particular both
exponents are at most $d_\ell(\lambda)$.
\end{lemma}

\begin{proof}
Put $y=-\ln Z$. By \eqref{eq:distance},
\begin{equation}\label{eq:y}
 D_i y-\ell\ln 2\le y_i\le D_i y .
\end{equation}
Choose $s>0$ and $\rho$ so that
$[D+(\ell-D)2^{-s}]/\ell<\rho<\lambda$.
For a cutoff $Y_0>\ell\ln2$ let $g=y^{-s}$ on $Y_0\le y<\infty$
and zero elsewhere. On this range $Tg/g$ is bounded by the average
of $(D_i-\ell\ln 2/y)^{-s}$, since a child below the cutoff contributes
zero. The limiting average is at most $[D+(\ell-D)2^{-s}]/\ell$.
Choose $Y_0$ large enough that $Tg/g\le\rho$ there. For $y<Y_0/\ell$
no child enters the support. Positivity of $F$ on the intervening
compact interval gives $Tg\le\rho g+CF$ everywhere. Iteration yields
\[
 \E g_n\le\rho^n g(W)+CF(W)\sum_{j=0}^{n-1}\rho^{n-1-j}\lambda^j
          =O_W(\lambda^n).
\]

Select all leaves with $Z_i^{(n)}\le N^{-2}$. Their total bit error is
at most $1/(2N)$. On the others $y<2\ln N$, so
$I\le C(F+(1+\ln N)^s g)$ by splitting at $Y_0$.
Dropping the negative term in \eqref{eq:account} bounds the gap for
this set, which is eventually feasible under both criteria. Optimizing
can only decrease the gap. Every $u>d_\ell(\lambda)$ absorbs the
polynomial prefactor.
\end{proof}

For the converse the negative term in \eqref{eq:account} is the
difficulty. A single fluctuation bound controls the total entropy
of the selected decisions at fixed block error.

\begin{lemma}[Selected entropy]\label{lem:selected}
For any invertible binary linear transform of $N$ independent uses of
a BMS channel, an information set with SC block error at most $e<1$
satisfies
\[
 \sum_{i\in\mathcal I} H(U_i\mid U_{<i},Y)
 \le \log\frac{2}{1-e}+\sqrt{\frac{32N}{1-e}},
\]
where $U$ is the ordered vector in the all-fair experiment.
\end{lemma}

\begin{proof}
We apply the likelihood estimate and observation-hiding argument
of Eriksson \cite[Lemma~4 and Eq.~(6), pp.~10--11]{Eriksson}.
In the all-fair experiment write $P_i$ for the posterior probability
of the realized bit given its true prefix and all outputs. Within
this proof $D$ denotes a fixed subset of positions. Set
$S_D=-\sum_{i\in D}\log P_i$. Conditional on outputs and tie coins,
replace the posterior transition at each information bit by a point
mass at the decision for that prefix. Keep the other transitions.
This defines a probability law on paths. On every successful path
the original mass equals the new mass times $2^{-S_{\mathcal I}}$.
Summing over just the successful paths above the threshold gives
\[
 \Pr(\text{success},\ S_{\mathcal I}\ge t)\le 2^{-t}.
\]
Transitions on null prefixes can be completed arbitrarily.

For the variance, hide the $j$th physical observation and let $Q_i$
be the resulting probabilities along the same path. Write
$B_D=\sum_{i\in D}\log(P_i/Q_i)$. All realized probabilities are
positive almost surely. Replacing only the transitions in $D$ by the
reduced ones yields $\E[2^{-B_D}\mid Y]\le1$ by summing over the
original support. On the other hand, independence and invertibility give
\[
 2^{B_D+B_{D^c}}=2\Pr(X_j\mid Y_j)\le2
\]
at the realized input. For $s\ge0$ the hybrid law gives
$\Pr(B_D<-s)\le2^{-s}$, also for $D^c$. Since
$B_D>1+s$ implies $B_{D^c}<-s$, we obtain
$\Pr(|B_D|>1+s)\le2\cdot2^{-s}$. Integrating this tail gives
$\E B_D^2\le1+4/\ln2+4/(\ln2)^2<16$.

Flipping the hidden fair input translates $U$ by the $j$th column
of the transform. Under the reduced posterior this translation
preserves both the joint mass of a prefix and its next bit and the
mass of the prefix alone. Hence the realized $Q_i$ are unchanged.
The reduced sum $S_D+B_D$ is a function of the pairs other than $j$.

Let $\mathcal F_j=\sigma((X_k,Y_k):1\le k\le j)$ and
$\Delta_j Z=\E[Z\mid\mathcal F_j]-\E[Z\mid\mathcal F_{j-1}]$.
Independence gives $\Delta_j(S_D+B_D)=0$ for the $B_D$ obtained
by hiding observation $j$. Each $\Delta_j$ is an orthogonal
projection, so $\|\Delta_j S_D\|_2^2=\|\Delta_j B_D\|_2^2\le16$.
The sums are square integrable since $p\log^2p$ is bounded on $[0,1]$.
Orthogonality of the differences gives $\Var S_D\le16N$.

Take $D=\mathcal I$ and $t=\log(2/(1-e))$. Then
$\Pr(S_D<t)\ge(1-e)/2$. If $\E S_D>t$, Chebyshev's inequality bounds
the excess by $\sqrt{32N/(1-e)}$. Otherwise the asserted bound is
immediate. In either case $\E S_D=\sum_{i\in D}H(U_i\mid U_{<i},Y)$.
\end{proof}

After division by $N$ the cost of the selected bits is $O_e(N^{-1/2})$.
A lower potential that decays more slowly gives an operational converse.

\begin{lemma}[Lower transfer]\label{lem:lower}
Suppose $0\le f\le C\min(H,I)$, $Tf\ge\lambda f$, $f(W)>0$ and
$\ell^{-1/2}<\lambda<1$. At every fixed target $0<e<1$ the gap under
either criterion is eventually at least $f(W)\lambda^n/(2C)$.
Both exponents are at least $d_\ell(\lambda)$.
\end{lemma}

\begin{proof}
The sum constraint implies the block constraint by \eqref{eq:genie}.
On unselected leaves $f/C\le I$, while on selected leaves $f/C\le H$.
Replacing the unselected sum in \eqref{eq:account} by the full
potential sum thus costs at most one additional copy of the selected
entropy. For any feasible set,
\[
 I(W)-\frac{|\mathcal I|}{N}
 \ge \frac{T^nf(W)}C-\frac2N\sum_{i\in\mathcal I}H_i^{(n)}
 \ge \frac{\lambda^nf(W)}C-O_e(N^{-1/2})
\]
by Lemma~\ref{lem:selected}. Since $N^{-1/2}/\lambda^n=
(\lambda\sqrt\ell)^{-n}\to0$, this excludes every $u<d_\ell(\lambda)$
in \eqref{eq:def}. In fact, fix $A,W$ and take any sequence of
information sets under the specified SC decoder with
$I(W)-|\mathcal I|/N<f(W)\lambda^n/(2C)$ eventually. If success were
at least $\epsilon\in(0,1)$ on a subsequence, that subsequence would
be feasible at the fixed target $1-\epsilon$, contradicting the
bound just proved. Thus success tends to zero.
\end{proof}

\section{A binomial comparison for ordered entropies}\label{sec:maj}

Let $X$ be uniform on $\F^\ell$, let $Y$ be the observations of
$X$, and let $U$ be a bijection of $\F^\ell$ applied to $X$.
Write $H_{[1]}\ge\cdots\ge H_{[\ell]}$ for the decreasing rearrangement
of the bit entropies. The equal-capacity BEC is maximal in the
more-capable order \cite{GNSW}. We derive the corresponding vector
comparison for arbitrary output alphabets. At order two it bounds
the separation of two points at which we compare slopes. At large
orders it bounds sums of concave functions.

\begin{proposition}\label{prop:maj}
Let $U$ be any bijective function of $\ell$ independent fair bits,
with $H_i=H(U_i\mid U_{<i},Y)$ for independent uses of $W$. For
$1\le k\le\ell$,
\begin{equation}\label{eq:majorization}
 \sum_{i=1}^k H_{[i]}\le\E\min(k,B)
    =\sum_{i=1}^k\Pr(B\ge i),\qquad B\sim\Bin(\ell,H).
\end{equation}
There is equality for $k=\ell$.
\end{proposition}

\begin{proof}
First consider one use with input probability $r$ for bit one.
The equal-capacity BEC has mutual information $I(W)h(r)$ at this
prior. To bound the mutual information of $W$, denote its fair
output law by $Q$ and its law at prior $r$ by $Q_r$. The two
conditional output laws have equal divergence from $Q$ by symmetry.
Both divergences are therefore $I(W)$, in bits. Splitting the log
likelihood ratio at $Q_r$ gives
\[
 I_r(X;Y)=I(W)-D(Q_r\Vert Q).
\]
Under $Q$ the density $dQ_r/dQ$ is one plus $(1-2r)$ times the
signed posterior bias, whose law is symmetric. Averaging the two
signs and using the series in Section~\ref{sec:transfer} gives
\[
 D(Q_r\Vert Q)=\sum_{j\ge1}c_j(1-2r)^{2j}\E d^{2j}
   \ge (1-h(r))I(W),\qquad
 c_j=\frac{1}{(\ln2)2j(2j-1)}.
\]
Indeed, the $c_j$ sum to one. For independent indices $J,J'$ with
these probabilities and nonincreasing sequences $a_j=(1-2r)^{2j}$,
$b_j=\E d^{2j}$, the product
$(a_J-a_{J'})(b_J-b_{J'})$ is nonnegative. Taking expectations
gives the inequality. Thus $I_r(X;Y)\le I(W)h(r)$. Alternatively,
for a binary symmetric channel with crossover $p$, the convexity
in Mrs.~Gerber's lemma \cite{WZ} bounds the output entropy as a
function of $h(r)$ by the chord from $h(p)$ to $1$. In the BMS
mixture representation the crossover is revealed and independent
of the input. Averaging gives the same comparison.

Select $k$ positions by their bit entropies before observing $Y$.
Here $T$ denotes the selected vector. Dropping unselected earlier
bits from each conditioning set bounds the sum of selected
entropies by
\[
 H(T\mid Y)=H(T)-I(X;Y)+I(X;Y\mid T).
\]
Replacing the physical channels one at a time by equal-capacity BECs
leaves $I(X;Y)=\ell I(W)$ unchanged. It can only increase the last
term. Indeed, the joint law of $T$ and all the other outputs is
unchanged. Conditional on them, the contribution of the replaced
observation is the mutual information for its single input bit at
the resulting prior, to which the preceding comparison
applies. This use of the chain rule requires no independence of the
bits after conditioning.

Given the erasure pattern and the revealed bits, $T$ takes at most
$\min(2^k,2^B)$ values. For linear $T$ its conditional entropy is
exactly the rank of the erased columns. Choosing the $k$ largest
entries proves the bound, and invertibility gives equality of the
totals. The SC error transfer in Section~\ref{sec:transfer} still
requires linearity.
\end{proof}

For $\ell=2$ and $x=H$, the entropies are $x-d_0,x+d_0$ in increasing
order, with $0\le d_0\le x(1-x)$. For the \Ar{} kernel on the BEC the
two values are $x^2$ and $2x-x^2$. Thus the erasure pair gives the
largest possible separation. We next show how to use this comparison
with a finite polygonal witness without assuming its concavity.

\section{One-dimensional certificates for the binary transform}\label{sec:one}

A check at the parent knots alone would miss the points where a
child crosses a knot. We enclose the child arguments by affine
functions and test their knot preimages as well. This gives two
uses of the same polygon. It bounds the gap from below on BMS
channels and, after an endpoint correction, from above on the BEC.
The routine \id{entropy\_and\_erasure\_checks} constructs the polygon
and verifies the finite inequalities in both arguments.

\subsection{Constructing the polygon}

Reflection about $1/2$ reduces the construction to the left half.
The mesh starts with $[0,\delta]$, where $\delta=2^{-68}$, followed
by the dyadic intervals $[2^{-j},2^{1-j}]$, $2\le j\le68$, each
subdivided into $8192$ equal parts. There are $548\,865$ intervals
in total, with common coordinate denominator $D_*=8192\cdot2^{68}$.
The initial height at $x=z/D_*$ is $10^{20}z(D_*-z)$. Each update
evaluates the current linear interpolant at $x^2$ and $2x-x^2$,
reflecting into the left half before interpolation. The new height
is the floor of the average of the two separately floored values.
Let $f$ be the symmetric linear interpolant after 150 updates.
Only its final inequalities matter, so no convergence claim is needed.

\subsection{Entropy lower bound}

Put $\lambda_-=0.826032523$. We prove
\begin{equation}\label{eq:entcert}
 f(x-d_0)+f(x+d_0)\ge 2\lambda_- f(x)
 \qquad (0\le d_0\le x(1-x)).
\end{equation}
By reflection we may assume $x\le1/2$. The routine checks that
$f(0)=0$ and that all slopes on the left half are positive. It also checks
\begin{align}
 f'(y)&\ge f'(z) &&(0<y\le z\le1/2,\ z\ge3y/2),\label{eq:slope}\\
 f(4x/5)&\ge 7f(x)/10 &&(0\le x\le1/2).\label{eq:scale}
\end{align}
The derivatives are taken off the knots. For a parent interval with
left endpoint $a$, the maximum in the slope comparison runs from the
interval containing $3a/2$ to the midpoint, taking the right interval
at a knot. This covers every required $z$ for all $y$ in the interval.
For \eqref{eq:scale}, testing the knots of either side suffices, since
the difference is affine between successive knots.

While $x+d_0\le1/2$ and $d_0<x/5$, monotonicity and
\eqref{eq:scale} give a sum at least $1.7f(x)>2\lambda_-f(x)$
for $x>0$. For $d_0\ge x/5$ below the midpoint we have
$x+d_0\ge3(x-d_0)/2$. By \eqref{eq:slope} the derivative of the
sum in $d_0$ is nonpositive off the knots. Once $x+d_0$ passes
the midpoint both terms are nonincreasing, even if this happens
before $x/5$. By continuity it remains to check the extreme
$d_0=x(1-x)$, which also covers $x=0$.

For a function $g$ let $[g]_{a,b}$ denote its affine chord on a mesh
interval $[a,b]$. Put
\[
 u(x)=x^2,\qquad v(x)=2x-x^2,\qquad
 v_*(x)=\min\{v(x),(1-x)^2\},\qquad \tau=(b-a)^2/4 .
\]
On intervals with $a>0$ use the two affine arguments
$[u]_{a,b}-\tau$ and $[v_*]_{a,b}-\tau$, clipping each from below at
zero. They minorize $u$ and $v_*$, respectively. Indeed, a quadratic
with leading coefficient $\pm1$ differs from its chord by at most
$\tau$, and the chord of the minimum lies below both chords. On the
first interval use zero and $[v]_{0,\delta}$, valid by concavity of $v$
there. Monotonicity on the left half gives a lower bound on
$f(u(x))+f(v(x))$.

The difference between this lower bound and $2\lambda_- f(x)$ is
affine between consecutive breakpoints. These are the two parent
endpoints and the preimages of left-half knots under either affine
argument, including zero for clipping. Sorting the two images of
each interval handles either orientation. At a fractional position
$p/d$ the common scale $4dD_*^2$ clears the interpolation
denominators, so every comparison is integral.

This proves \eqref{eq:entcert}. Proposition~\ref{prop:maj} gives
$T(f\circ H)\ge\lambda_-(f\circ H)$. The finite polygon is comparable
to $\min(x,1-x)$, by the strictly positive left slopes and reflection.
As $\lambda_->1/\sqrt2$, Lemma~\ref{lem:lower} applies.
The exact comparison $2^{49419}\lambda_-^{179230}>1$ gives
$d_2(\lambda_-)>179230/49419>3.62674275$.

\subsection{Erasure upper bound}

The BEC remains an erasure channel under both branches, with erasure
probabilities $u(x),v(x)$ at parent erasure probability $x$. Here
$H=Z=x$. The linear behavior of $f$ at zero would give an average
ratio tending to one. Instead define
\[
 F(x)=
 \begin{cases}
 f(\delta)\sqrt{x/\delta},&0\le x\le\delta,\\
 f(x),&\delta\le x\le1/2,
 \end{cases}
 \qquad F(1-x)=F(x).
\]
Put $\lambda_B=0.826032543$. On $0<x\le\delta$ the finite comparisons
give
\[
 F(2x)\le (2\lambda_B-10^{-9})F(x).
\]
For $2x\le\delta$ the ratio is $\sqrt2$. For $2x\in[\delta,2\delta]$
the left side is polygonal, and testing its knots suffices by concavity
of the right side. The routine squares the nonnegative terms to perform
these comparisons. Since $F(x^2)/F(x)=\sqrt{x}\le2^{-34}<10^{-9}$
and $F(v(x))\le F(2x)$ on the tail, the required bound follows there.

On every other left-half interval $[a,b]$, let $L_a$ be the maximum
positive slope of $f$ from $v(a)$ to $1/2$, taken as zero for
$v(a)\ge1/2$. The upper estimate used is
\begin{align*}
 F(u(x))+F(v(x))
 &\le f([u]_{a,b}(x))+f([v]_{a,b}(x))\\
 &\quad+\ind_{\{a^2<\delta\}} f(\delta)b/\sqrt\delta+\tau L_a .
\end{align*}
Indeed $u$ lies below its chord on the increasing half, and the extra
tail term bounds the full modified value whenever $x^2<\delta$. The
second argument stays in $[\delta,3/4]$ and lies above its chord by at
most $\tau$. Only positive slopes can increase the value, even on an
interval crossing the fold. Comparing this estimate with
$2\lambda_B f(x)$ at both parent endpoints and every preimage of
a knot of the reflected polygon under either chord exhausts the
affine pieces.

Thus $TF\le\lambda_B F$ on the erasure family. By symmetry the modified
tail also dominates a constant times $1-x$ near one. Lemma~\ref{lem:upper}
with $D=1$ and $2^{38148}\lambda_B^{138353}<1$ give
$d_2(\lambda_B)<138353/38148<3.62674322$, as required for
Theorem~\ref{thm:binary}. Outside the erasure family, what must we
retain about the parent to control both children?

\section{What two posterior moments determine}\label{sec:moments}

Write $-$ for parity and $+$ for the second bit given parity.
Conditional on the two outputs the signed biases multiply, so the
parity overlap for posterior overlaps $u,w$ is
$c(u,w)=\sqrt{u^2+w^2-u^2w^2}$. In the opening example the erasure
channel has overlap one with probability $3/5$ and zero otherwise,
so $Z_-=1-(2/5)^2=21/25$. The binary symmetric channel has constant
overlap $3/5$, so $Z_-=c(3/5,3/5)=3\sqrt{41}/25$. Both have
$Z_+=9/25$. A one-step bound based on $Z$ alone must allow both
parity values at the same parent.

\subsection{A limitation of scalar one-step contraction}\label{sec:barrier}

\begin{proposition}\label{prop:barrier}
Let $F:[0,1]\to[0,\infty)$ be bounded and bounded away from zero on
compact subintervals of $(0,1)$. If for every BMS channel
\[
 \tfrac12\bigl(F(Z_-)+F(Z_+)\bigr)\le\rho F(Z),\qquad 0<\rho<1,
\]
then $\rho\ge0.86264028$. Consequently $d_2(\rho)>4.69111$.
\end{proposition}

\begin{proof}
For $x\in[0,1]$ put
\[
 L(x)=x\sqrt{2-x^2},\quad U(x)=2x-x^2,\quad
 a_*=\frac{76677}{131072},\quad B(x)=\max\{L(x),\min\{a_*,U(x)\}\}.
\]
At each use independently mix an erasure channel of overlap $x$
and a binary symmetric channel with constant overlap $x$. Reveal
the component label. For either known parity the two possible
input words differ in both coordinates. Their overlap is the
product $x^2$, hence $Z_+=x^2$ for every mixture. By the formula
for $c(u,w)$, $Z_-$ is a continuous quadratic in the mixing
probability with endpoint values $L(x)$ and $U(x)$. As $L(x)\le U(x)$,
some mixture attains $B(x)$. Both endpoint maps are nondecreasing,
hence so is $B$.

Define $Kf(x)=(f(x^2)+f(B(x)))/2$. To bound the growth of its
iterates from below, \id{scalar\_obstruction} constructs a step
function on $n=131072$ equal cells indexed by
$\min(n-1,\lfloor nx\rfloor)$. The three cells at each end have
height zero. The remaining heights start at $10^{40}$. Monotonicity
encloses each branch image between its floored endpoint indices,
inclusive, computed by integer division and an integer square root.
Each of 99 updates replaces a retained height by the floored average
of the two minima over these ranges.

For the resulting step function $u$, the routine checks positivity on
the $131066$ retained cells and verifies that the average of the two
minima is at least $0.86264028$ times the parent height. On the six
zero-height cells the inequality is automatic. Thus $Ku\ge0.86264028u$
on the whole interval. The support is separated from the endpoints,
so $F\ge c u$ for some $c>0$. For $0<x<1$ attainability gives
$KF\le\rho F$. Both branches stay in $(0,1)$, so positivity of $K$
implies there for every $k\ge1$ that
\[
 \rho^kF(x)\ge K^kF(x)\ge c K^ku(x)\ge c(0.86264028)^k u(x).
\]
Take $k$th roots at any $x$ with $u(x)>0$ and let $k\to\infty$.
Finally $2^{450}(0.86264028)^{2111}>1$ gives $d_2(\rho)>2111/450>4.69111$.
\end{proof}

The comparison concerns the exponent delivered by this one-step
inequality. Successive applications of $K$ may choose unrelated
channels at successive depths. No such trajectory is required to occur
in a polarization tree, so the proposition imposes no lower bound of
$4.69111$ on the SC exponent.

\subsection{Coordinates and exact child identities}

The two channels in the example occupy opposite ends of the
moment range. To distinguish them, normalize the second moment by
\[
 x=\E z=Z,\qquad b=\E z^2,\qquad
 t=\frac{x-b}{x(1-x)},\qquad q=xt,\qquad v=1-(1-x)t=\frac bx .
\]
We use $t$ only for $0<x<1$. Since $x^2\le b\le x$, we have
$0\le t\le1$ and $v-q=1-t$. At an erasure channel $t=0$ and at a
constant-overlap channel $t=1$. The mixture in
Proposition~\ref{prop:barrier} realizes every intermediate $t$ by
giving weight $t$ to the latter component.

For independent copies $u,w$ of $z$, put $c=c(u,w)$ and
$\beta=\sqrt{(1-u^2)(1-w^2)}$. Multiplying the two binary posterior
pairs and conditioning on parity gives two possible second-bit overlaps
$uw/(1\pm \beta)$ with respective probabilities $(1\pm \beta)/2$,
up to exchange of the parity labels. Omit events of probability zero.
Averaging the first two powers gives
\begin{equation}\label{eq:children}
 \begin{aligned}
 x_-&=\E c, & b_-&=2b-b^2,\\
 x_+&=x^2, & b_+&=\E\frac{u^2w^2}{c^2}.
 \end{aligned}
\end{equation}
At $c=0$ both bits are known and the quotient is defined to be zero.
We use $t_\pm=(x_\pm-b_\pm)/(x_\pm(1-x_\pm))$ for the corresponding
normalized moments when the parent is interior.

\subsection{Enclosing the parity child}

The moments fix $b_-$ exactly. It remains to control the deficit
of $x_-$ from the erasure value. Set
$r=(2x-x^2-x_-)/[x(1-x)^2]$ and define
\[
 F_0(s)=\frac{2}{2-s+\sqrt{2-s^2}},\qquad
 R(x,r)=2-x-(1-x)^2r .
\]
We claim that
\begin{align}
 \frac{xt^2 F_0(v)}{v}&\le r\le t F_0(q),\label{eq:rrange}\\
 x_-&=xR(x,r),&
 t_-&=\frac{t(2+xt)-r}{R(x,r)(1+xr)}.\label{eq:minus}
\end{align}
To bound $\E c$, fix $0<w<1$. The third derivative of $c(u,w)$ in
$u$ is $-3w^2(1-w^2)^2u/c^5\le0$. The Hermite quadratic at $0$ and
the double node $v$ majorizes $c$, while the quadratic at the double
node $q$ and $1$ minorizes it. Indeed the remainder has the sign of the
third derivative times $u(u-v)^2$ or $(u-q)^2(u-1)$, respectively, by
three applications of Rolle's theorem. The cases $w=0,1$ are linear
or constant.

The laws on $\{0,v\}$ and $\{q,1\}$ placing masses $x/v$ at $v$
and $(1-x)/(1-q)$ at $q$, respectively, match both moments.
Every quadratic therefore has the same expectation under either
law as under the original one. Each interpolant agrees with $c$
on the corresponding support. We may first replace one argument
and then, by symmetry and independence, the other. Using the law
on $\{0,v\}$ twice bounds $x_-$ above, and using the one on
$\{q,1\}$ twice bounds it below.

For $t=0$ the overlap takes values in $\{0,1\}$, so $r=0$ directly.
For $t>0$ let $s$ denote the interior atom of either law, of mass
$p_s$. Then $p_s s(1-s)=x-b$. The difference $u+w-uw-c(u,w)$
vanishes unless both atoms are interior. Rationalizing at $(s,s)$
using $(2-s)^2-(2-s^2)=2(1-s)^2$ gives
\[
 2x-x^2-\E c=p_s^2 s(1-s)^2 F_0(s)
                 =\frac{(x-b)^2}{s}F_0(s).
\]
The upper bound on $x_-$ gives the lower bound on the deficit.
Dividing both deficit bounds by $x(1-x)^2$ gives
\eqref{eq:rrange}. For $t=1$, $q=v=x$
and the bounds agree. Substituting $b=x-x(1-x)t$ yields
\[
 1-x_-=(1-x)^2(1+xr),\qquad
 x_--b_-=x(1-x)^2\bigl(t(2+xt)-r\bigr),
\]
which proves \eqref{eq:minus}. The function $F_0$ is increasing and
$F_0(s)/s$ is decreasing on $(0,1]$, since the derivative of
$s(2-s+\sqrt{2-s^2})$ is
$2-2s+2(1-s^2)/\sqrt{2-s^2}\ge0$.

\subsection{Enclosing the second child}

For the plus child $x_+=x^2$ is fixed. Subtracting $b^2$ from
$b_+$ removes the contribution of endpoint atoms and leads to the
second lower bound in
\begin{equation}\label{eq:plus}
 \max\left\{\frac{x^4}{b_-},\ b^2+(x-b)^2 L\right\}
   \le b_+\le
 \min\left\{\frac{b}{2-b},\ \frac{x^2+b^2}{2}\right\}.
\end{equation}
The first lower bound follows from Cauchy--Schwarz on $uw/c$ and
$c$, with $uw/c=0$ at $c=0$. The fraction in \eqref{eq:children}
is separately concave in $u^2,w^2$ (identically zero when either
fixed argument is zero). Jensen's inequality applied twice gives
the first upper bound. For the second, $u^2+w^2\ge2uw$ gives
$c^2\ge uw(2-uw)$, and $1/(2-s)\le(1+s)/2$ on $[0,1]$.

We derive a computable choice of $L$ that improves on $b_+\ge b^2$.
If $x=b$ set $L=0$. Otherwise let $\nu$ be the law of $u$ reweighted
by $u(1-u)/(x-b)$ and let $a=\E_\nu u$. The endpoint atoms drop out.
In fact $\E_\nu(1/u)=(1-x-\Pr(u=0))/(x-b)\le 1/q$, so Jensen's
inequality gives $a\ge q>0$. Subtracting $b^2=\E(u^2w^2)$ before
reweighting gives
\begin{align}
 \frac{b_+-b^2}{(x-b)^2}
 &=\E_{\nu\otimes\nu}
      \frac{(1+u)(1+w)}{u/w+w/u-uw}\notag\\
 &\ge\frac{\bigl(\E_\nu\sqrt{1+u}\bigr)^4}{2a/q-a^2}.
 \label{eq:Lraw}
\end{align}
Indeed the mean denominator is $2a\E_\nu(1/u)-a^2$, and
Cauchy--Schwarz bounds the mean quotient below by the squared mean
of the square root of the numerator divided by the mean denominator.

The following elementary bounds further reduce \eqref{eq:Lraw} to
the mean $a$ alone.
\begin{equation}\label{eq:minorant}
 \sqrt{1+u}\ge1+0.4142u+0.06u(1-u),\qquad
 \E_\nu u(1-u)\ge\frac{(1-a)^2q}{1-q}.
\end{equation}
For the first, put $\gamma=0.4742$ and $\xi=0.06$. Subtract the
square of $1+\gamma u-\xi u^2$ from $1+u$ and divide by $u>0$.
The resulting polynomial
$1-2\gamma+(2\xi-\gamma^2)u+2\gamma\xi u^2-\xi^2u^3$
has increasing derivative on $[0,1]$, still negative at one.
Its value at one is strictly positive since
$2\cdot10000^2-14142^2=3836$. For the second bound apply
Cauchy--Schwarz to $\sqrt{u(1-u)}$ and $\sqrt{(1-u)/u}$ under $\nu$
and use $\E_\nu[(1-u)/u]\le(1-q)/q$.

Take $T_0=2048$. Given a lower bound $i/T_0\le q$, $1\le i<T_0$,
the routine \id{lower\_L} uses the minimum over $i\le j\le T_0$ of
\begin{equation}\label{eq:L}
 \frac{\bigl[1+0.4142(j-1)/T_0+
             0.06(1-j/T_0)^2 i/(T_0-i)\bigr]^4}
      {2j/i-(j/T_0)^2}.
\end{equation}
For $(j-1)/T_0\le a\le j/T_0$ the numerator bounds that of
\eqref{eq:Lraw} below by \eqref{eq:minorant}, and the denominator
bounds it above since $2a/q-a^2$ increases in $a$ and decreases in
$q$. The bins cover $a\ge q$ including equality. Capping the result at
five and rounding down to a multiple of $10^{-12}$ preserve validity.
For $i=0$ use $L=0$.

As boundary checks, at $t=0$ both children have $t_\pm=0$. At $t=1$,
$u=w=x$ almost surely, so $r=F_0(x)$, $t_-=1$ and
$t_+=1/(2-x^2)$. At $x=0,1$ both children remain at the endpoint,
without any normalization.

\section{The uniform two-moment certificate}\label{sec:cells}

\subsection{Potential and grid}

For a fixed parent height we need only an upper bound on the
height in each child region. Thus a positive step function suffices, even across
its discontinuities. In this section $n=4096$ denotes grid resolution
in place of depth, and $m=512$. The cell of $(x,t)$ has indices
\[
 i=\min\{n-1,\lfloor nx\rfloor\},\qquad
 j=\min\{m-1,\lfloor mt\rfloor\}.
\]
For an array of strictly positive integers $h_{ij}$ define
\begin{equation}\label{eq:table}
 F(W)=[x(1-x)]^{3/4}h_{ij}\quad(0<x<1),\qquad F=0\quad(x=0,1).
\end{equation}
For the parent we keep the assigned height $h_{ij}$. To enclose
its children, we allow every point of the closed parent rectangle
$[a,B]\times[J,U]$. Write
\[
 v_0=1-(1-a)U,\qquad w=1-(1-B)J,\qquad q_0=aJ,\qquad b_0=a v_0 .
\]
Thus $v_0\le v\le w$, $q\ge q_0$ and $b\ge b_0$. Closed rectangles
ensure coverage even when a child is exactly on a grid boundary.

\subsection{Plus rectangle}

The first coordinate lies in $[a^2,B^2]$. For the second use
$t_+=(1-b_+/x^2)/(1-x^2)$. Substitution of the upper bounds of
\eqref{eq:plus} gives the lower estimates
\[
 \frac{t(1+v)}{2(1+x)},\qquad
 \frac{(1+x^2)t-(1-x)}{x(2-b)(1+x)}.
\]
It follows that
\begin{equation}\label{eq:pluslow}
 t_+\ge\max\left\{
 \frac{J(1+v_0)}{2(1+B)},\
 \frac{(1+a^2)J-(1-a)}{B(2-b_0)(1+B)}
 \right\}.
\end{equation}
A negative second numerator can be ignored because the first bound is
nonnegative. Upper estimates reverse the comparison with $b_+$.
The two lower bounds in \eqref{eq:plus} give, using
$1-b=(1-x)(1+q)$,
\[
 t_+\le\frac{t[2-(1-x)(1+L)t]}{1+x},
 \qquad
 t_+\le\frac{1-(1-x)(1+q)^2/(1+x)}{b(2-b)} .
\]
Therefore take the smaller of
\begin{equation}\label{eq:plusup}
 \max_{0\le u\le U}\frac{u[2-(1-B)(1+L)u]}{1+a},
 \qquad
 \frac{1-(1-B)(1+q_0)^2/(1+B)}{b_0(2-b_0)} ,
\end{equation}
omitting the second at $b_0=0$. Indeed, its numerator increases
when $x$ is replaced by $B$ and $q$ by $q_0$, while $b(2-b)$
is increasing in $b$. Here $L$ uses $i=\lfloor T_0 q_0\rfloor$
in \eqref{eq:L}. The quadratic attains its maximum at $U$ or at
the vertex if it is inside the interval. Before taking the power
$3/4$, the weight ratio is $x_+(1-x_+)/[x(1-x)]=x(1+x)\le B(1+B)$.

\subsection{Minus rectangles}

By the monotonicities following \eqref{eq:minus}, the full parameter
range lies between
\[
 aJ^2 F_0(w)/w\qquad\text{and}\qquad U F_0(BU).
\]
Here $w>0$ on every cell. The enclosure rounds outward at scale
$P=10^{15}$ and is intersected with $[0,1]$. Specifically, put
$D_0=nm$, $W_0=D_0w$, $Q_0=D_0BU$ and
$k(z)=\lfloor P\sqrt{2D_0^2-z^2}\rfloor$ for integral $z$.
The lower endpoint uses $k(W_0)+1$ for the radical in its denominator
and the floor of the scaled quotient. The upper uses $k(Q_0)$ and
one plus the floor of its scaled quotient. These directions are
valid even at exact squares. Flooring the equally spaced division
points at the same scale gives 17 pieces with shared endpoints.

For one piece $[r,s]$ write $u$ for the true parameter. Differentiation
gives $\partial_x(xR(x,u))=(1-x)[2-u(1-3x)]\ge0$ and $xR(x,u)$
decreases in $u$. Hence
\[
 a R(a,s)\le x_-\le B R(B,r).
\]
For any auxiliary $u\in[0,1]$ and $0<x<1$ we have $xR(x,u)>0$
and $1-xR(x,u)=(1-x)^2(1+xu)>0$. Thus even beyond the realizable
range we can compare $(z-b_-)/(z(1-z))$ at $z=xR(x,u)$. For fixed
$b_-$ its derivative has numerator $(z-b_-)^2+b_-(1-b_-)\ge0$.
Hence $t_-$ is nonincreasing in $u$ at fixed $(x,t)$. Define
\[
 \begin{aligned}
 A_u&=\max\{R(a,u),R(B,u)\},& B_u&=\min\{R(a,u),R(B,u)\},\\
 X_u&=A_u(1+Bu),& \Delta&=B-a .
 \end{aligned}
\]
The concave quadratic $R$ satisfies
$1\le B_u\le R(x,u)\le A_u+\Delta^2/4$. Evaluating the lower bound
at $s$ and the upper bound at $r$ in \eqref{eq:minus} thus gives
\begin{equation}\label{eq:minusbox}
 \frac{[J(2+aJ)-s]_+}{(A_s+\Delta^2/4)(1+Bs)}
 \le t_-\le\frac{U(2+BU)-r}{B_r(1+ar)} .
\end{equation}
The lower bound uses $t_-\ge0$ whenever the lower numerator is negative.

The ratio of the weights before taking powers satisfies
\begin{align}
 \frac{x_-(1-x_-)}{x(1-x)}
 &=(1-x)R(x,u)(1+xu)\le M,\notag\\
 M&=(1-a)\left(\max\{X_r,X_s\}+\frac{\Delta^2}{2}
                  +\frac{B(1-a)^2(s-r)^2}{4}\right).\label{eq:M}
\end{align}
Indeed replace $1+xu$ by $1+Bu$. The product with $R(x,u)$ is then
quadratic in $u$, with leading coefficient $-B(1-x)^2$. Its chord
error is bounded by the last term in parentheses. At either endpoint
the allowance for maximizing $R$ over the parent interval is at most
$\Delta^2/4$ times a factor at most two.

\subsection{Integer comparison and conclusion}

Let $h_+$ and $h_-$ be the maximum heights in the respective child
rectangles. We include both endpoints of each coordinate by applying
the cell convention immediately above \eqref{eq:table} to both
bounds. This covers boundary points even when a height jumps.

Set $Q=10^{12}$, $\lambda=0.84916749$ and
\[
 w_+=1+\left\lfloor\bigl(Q^4[B(1+B)]^3\bigr)^{1/4}\right\rfloor .
\]
One integer division and two nested integer square roots give the
exact floor. In particular $w_+/Q\ge[B(1+B)]^{3/4}$. For each
parent and each piece the routine \id{arikan\_upper} checks
\begin{equation}\label{eq:comparison}
 S=2Q\lambda h_{ij}-w_+h_+>0,\qquad
 M^3(Q h_-)^4\le S^4 .
\end{equation}
Here $Q\lambda$ is integral. The strict sign check on $S$ permits
taking fourth roots, so
\[
 \frac{F(W_+)+F(W_-)}{[x(1-x)]^{3/4}}
 \le (w_+/Q)h_++M^{3/4}h_-\le 2\lambda h_{ij}.
\]
The certificate covers $4096\cdot512\cdot17=35\,651\,584$
comparisons. The endpoints $x=0,1$ satisfy the inequality directly.

In the integer representation, after base64 decoding and LZMA
decompression, unsigned base-$128$ integers are read with the least
significant groups first. Codes $2k,2k+1$
stand for $k,-k-1$. Partial sums from zero across each row are
added to the preceding row, initially zero. The decoder checks
positivity and exhaustion of the stream. On each included row,
two blocks of length $2^{\lfloor\log d\rfloor}$ anchored at the
ends cover an inclusive range of $d$ columns exactly. The endpoint
values of $R$ and the products $X_u$ use scales $n^2P$ and $n^3P^2$,
respectively. Writing $M=\mathtt{wt}/f_*$ with $f_*=4n^4P^2$,
the second test in \eqref{eq:comparison} becomes
$\mathtt{wt}^3 f_*(Qh_-)^4\le(S f_*)^4$.

Thus $TF\le\lambda F$ for \eqref{eq:table}. The finite positive table
gives the interior bounds, and $I\le1-Z^2$ gives $I\le CF$ near $Z=1$.
Lemma~\ref{lem:upper} applies since $D=1$. The integer comparison
$2^{451}(0.84916749)^{1912}<1$ gives $d_2(0.84916749)<1912/451<4.23947$.
The bounds here and in Section~\ref{sec:one} hold for both error
criteria. Their endpoints are independent of $e$, so monotonicity
in \eqref{eq:def} gives the same bounds for $\mumin$. This proves
Theorem~\ref{thm:binary}.

\subsection{How much slack is in the height table?}

Two binary symmetric channels expose a limit of the fixed table
even when their children are known exactly. With the indices and
heights of \eqref{eq:table} fixed, replacing $3/4$ by any $a>0$
still requires a uniform contraction factor above $0.84893$.

Indeed take a binary symmetric channel of overlap $x$. By the
$t=1$ identities in Section~\ref{sec:moments}, put
\[
 y=x\sqrt{2-x^2},\qquad r=x(1+x),\qquad
 s=\frac{y(1-y)}{x(1-x)} .
\]
The ratio of the average child potential to the parent potential is
$(h_+r^a+h_-s^a)/(2h)$, where the three heights are read at
$(x,1)$, $(x^2,1/(2-x^2))$ and $(y,1)$ in parent, plus, minus order.
The last two columns give strict lower bounds for the indicated
scaled powers.
\[
\begin{array}{c|rrr|rr}
 x & h & h_+ & h_- &
 \substack{10^6 r^{3/4}\\\text{lower bound}} &
 \substack{10^6 s^{3/4}\\\text{lower bound}} \\ \hline
 4131/8192 &10903027& 9488677&11791253& 812818&915908\\
 4095/4096 &13819715&13928644&13819715&1681330&  3284
\end{array}
\]
The routine \id{fixed\_height\_tests} brackets $y$ by consecutive
multiples of $10^{-18}$ using an integer square root. Both give
the same row index. Bounding the two factors of $y(1-y)$ separately
and comparing fourth powers verifies the table. Each row gives a
ratio above $0.84893$ at $a=3/4$.

In the first row $r,s<1$, so the same bound holds for $a\le3/4$.
In the second row $r>1.9$, $2^{-12}<s<2^{-10}$ and $h_+\ge h_-$.
For $a\ge3/4$ we have $r^a\log r>1/2$ and
$|s^a\log s|<12/128$, so this ratio is increasing.
Since $2^{125}(0.84893)^{529}>1$, changing only the power or
tightening the rectangles cannot yield an exponent below $4.232$
with these heights. This restriction does not apply to other tables.

\section{The large-kernel converse}\label{sec:converse}

We now turn to Theorem~\ref{thm:large}. The entropy comparison
\eqref{eq:majorization} suggests using $\sqrt{x(1-x)}$ as a potential.
For a binomial count of parameter $x$, the transition occurs on a scale
$\sqrt{\ell x(1-x)}$. Dividing by this potential removes the dependence
on $x$ in the interior. We truncate its endpoint slopes so that the
potential is also dominated by both entropy and capacity.

Write $L_0=\ln\ell$ throughout the large-order estimates. Constants in
$O(\cdot)$ and denoted by $C$ in these estimates are absolute and
may change between occurrences. Put
\[
 c=\ell^{1/4},\quad f_c(x)=\min\{cx,c(1-x),\sqrt{x(1-x)}\},
 \qquad G_c=\int_{\R} f_c(\Phi(t))\,dt.
\]
The hypograph of $f_c$ is the intersection of three convex sets.
Thus $f_c$ is concave, and its endpoint slopes give Lipschitz
constant $c$. We have $x(1-x)\le f_c(x)\le c\min(x,1-x)$ and
$G-G_c=O(1/c)$. Indeed the linear part on the left ends at
$1/(1+c^2)$. On the right half-line the integral loses mass only
when $u=1-\Phi(t)<c^{-2}$. Since
$u/\Phi'(t)=\int_0^\infty\exp(-tv-v^2/2)\,dv$ is bounded there,
the loss is at most $C\int_0^{c^{-2}}u^{-1/2}\,du$. Symmetry
gives the same bound on the other half.

For $B\sim\Bin(\ell,H)$ and $q_i=\Pr(B\ge i)$,
Proposition~\ref{prop:maj} gives
\begin{equation}\label{eq:hinges}
 \sum_{i=1}^{\ell} f_c(H_i)\ge\sum_{i=1}^{\ell}f_c(q_i).
\end{equation}
Indeed $\sum_i(z_i-t)_+$ is the maximum over $0\le k\le\ell$
of $\sum_{i\le k}z_{[i]}-kt$. The decreasing vector $(q_i)$ has the
larger sum for each such hinge. The concave polygon interpolating
$f_c$ at all coordinates of the two vectors and the endpoints is affine
minus a nonnegative combination of these hinges. The affine terms
have equal sums.

\begin{lemma}[Uniform binomial comparison]\label{lem:binomial}
For $0<x<1$ and all sufficiently large $\ell$,
\[
 \frac{\sum_{i=1}^{\ell} f_c(\Pr\{\Bin(\ell,x)\ge i\})}
      {\sqrt\ell\, f_c(x)}\ge G-O(\ell^{-1/4}L_0^{3/2}).
\]
\end{lemma}

\begin{proof}
Near the endpoints the linear truncation leaves enough slack for
a fourth-moment estimate. In the interior we will need a relative
comparison of both tails to recover $G$.
Write $m=\min(x,1-x)$, $a=\ell x$, $s=\sqrt{\ell x(1-x)}$ and
$q_i=\Pr(B\ge i)$ for $B\sim\Bin(\ell,x)$. For an independent
copy $B'$, counting the thresholds between $B$ and $B'$ gives
\[
 \sum_i f_c(q_i)\ge \sum_i q_i(1-q_i)=\tfrac12\E|B-B'|.
\]
The difference has variance $v=2s^2$ and fourth moment at most
$v+3v^2$. Indeed each independent centered difference takes values
in $\{0,\pm1\}$, so its fourth and second moments agree, and the
cross terms contribute at most $3v^2$. Interpolation gives
\[
 \E|B-B'|\ge\frac{v^{3/2}}{\sqrt{v+3v^2}}
             =\frac{v}{\sqrt{1+3v}}.
\]
Since $\ell m\le v\le2\ell m$ and $f_c(x)\le cm$, the ratio in
the lemma is at least $c_0\min(\sqrt\ell,m^{-1/2})/c$ for an
absolute $c_0>0$. For $m\le\kappa/c^2$ this exceeds $G$ if we first
choose $\kappa>0$ small and then take $\ell$ sufficiently large.

On the remaining range $s\ge\sqrt{\kappa/2}\,\ell^{1/4}$. We compare
the binomial masses to the masses $b_k$ of a normal $N(a,s^2)$ on
$[k-1/2,k+1/2)$. For $R=20\sqrt{L_0}$ and $|k-a|\le Rs$,
\begin{equation}\label{eq:local}
 \Pr(B=k)=b_k\bigl(1+O(R^3/s)\bigr).
\end{equation}
Since $\min(a,\ell-a)\ge s^2$ and $R=o(s)$ uniformly, the central
cells are interior. Both laws put $O(\ell^{-20})$ mass outside them.
Indeed, each centered Bernoulli summand $X$ satisfies
$\E e^{uX}\le\exp(u^2\E X^2)$ for $|u|\le1$, by
$e^z\le1+z+z^2$ on $[-1,1]$. Markov's inequality with
$u=\pm R/(2s)$ gives a total tail bound $2e^{-R^2/4}$.
For the normal law the half-cell shift costs at most $1/(2s)$ in
standardized distance. For consecutive central integers write
$d=k-a$. The log ratio of binomial masses is
\[
 \ln\left(1-\frac{d}{\ell-a}\right)
 -\ln\left(1+\frac{d+1}{a}\right)
 =-\frac{d+1/2}{s^2}+O\!\left(\frac{1+R^2}{s^2}\right),
\]
since $a,\ell-a\ge s^2$ and $1/a+1/(\ell-a)=1/s^2$. The leading
term is the log ratio of the normal densities at $k+1$ and $k$.
Summing over at most $2Rs+1$ steps shows proportionality up to
a relative $O(R^3/s)$ error. The density varies within a cell by a
relative $O(R/s)$, and normalizing the two central masses proves
\eqref{eq:local}.

Let $p_i=\sum_{k\ge i}b_k=\Phi((a-i+1/2)/s)$ and
$\gamma=CR^3/s$ for a large absolute $C$. Then $0\le\gamma<1$
for large $\ell$. Summing \eqref{eq:local} on either side of a
threshold bounds $q_i$ and $1-q_i$ below by $(1-\gamma)p_i$
and $(1-\gamma)(1-p_i)$, respectively, up to $O(\ell^{-20})$.
Projecting $q_i$ onto $[(1-\gamma)p_i,(1-\gamma)p_i+\gamma]$
therefore moves it by $O(\ell^{-20})$. The projection is of the
form $(1-\gamma)p_i+\gamma y$ with $0\le y\le1$. Concavity there
and the Lipschitz bound for the displacement give
\[
 \sum_{i=1}^{\ell} f_c(q_i)\ge
 (1-\gamma)\sum_{i=1}^{\ell} f_c(p_i)-O(c\ell^{-19}).
\]
The last sum of function values is $sG_c+O(1)$. Indeed the integrand
is unimodal with total variation one, so the full lattice sum with
spacing $1/s$ differs from $sG_c$ by at most one. The omitted tails
start at standardized distance at least $s-O(1/s)$ and are negligible
by the Gaussian tail bound and $f_c(u)\le\sqrt{u(1-u)}$.
Dividing the positive lower bound by $\sqrt\ell f_c(x)\le s$
gives at least $G-O(1/c+R^3/s+1/s)$, as required.
\end{proof}

Combining \eqref{eq:hinges} with Lemma~\ref{lem:binomial} and
dividing by $\ell$ gives $Tf\ge\lambda f$ for $f=f_c\circ H$ and
$\lambda=(G-\delta_\ell)/\sqrt\ell$. For each fixed order this $f$
is positive in the interior and bounded by $c\min(H,I)$. Since
$G>1$, we have $\lambda>\ell^{-1/2}$ for large $\ell$.
Lemma~\ref{lem:lower} gives the converse even when $D=\ell$.

\section{One flag for every channel}\label{sec:flag}

Can a single matrix attain the same leading constant on channels
whose word surprisal need not be binomial? We select a complete flag
$\F^\ell=C_0\supset C_1\supset\cdots\supset C_\ell=\{0\}$.
The row spans of $A_{1:i}$ realize its successive orthogonal
complements. We choose the flag using only counts of vectors of each
weight. Permutation invariance of independent channel uses will then
turn the counts into estimates for posterior masses. In particular,
we can choose $A$ before specifying the channel or its alphabet.

\subsection{Simultaneous weight bounds}

Write $M_w=\binom{\ell}{w}$ and $A_{iw}=\#\{v\in C_i:|v|=w\}$.
For all sufficiently large $\ell$ one can choose an ordered matrix
satisfying
\begin{equation}\label{eq:weights}
 A_{iw}\le M_w 2^{-i}+\ell^2\sqrt{M_w2^{-i}}
       \qquad (0\le i\le\ell,\ 1\le w\le\ell)
\end{equation}
and the same inequalities for $C_i^\perp$ with $i$ replaced by
$\ell-i$ on the right.

To prove this, choose $A$ uniformly in $\GL_\ell(\F)$. Invariance under
invertible changes of input coordinates makes $C_i$ a uniform subspace
of codimension $i$. Write $r=2^{\ell-i}-1$ and $h_*=2^\ell$. A given
nonzero vector belongs to $C_i$ with probability $r/(h_*-1)\le2^{-i}$.
Two distinct nonzero binary vectors are linearly independent, so the
group acts transitively on their ordered pairs. The probability for a
specified pair is
\[
 \frac{r(r-1)}{(h_*-1)(h_*-2)}
 \le \left(\frac{r}{h_*-1}\right)^2 .
\]
The membership indicators have nonpositive covariance, giving
$\Var A_{iw}\le M_w2^{-i}$. The dual subspaces are uniform as well.
For each count, the threshold in \eqref{eq:weights} exceeds its
mean by at least $\ell^2\sqrt{M_w2^{-i}}$, so Chebyshev's inequality
gives failure probability at most $\ell^{-4}$. A union bound over
the $2\ell(\ell+1)$ primal and dual counts gives
$2\ell(\ell+1)/\ell^4=o(1)$, without a union over channels. Fix a
matrix passing \eqref{eq:weights} and its dual counterpart.

Let $u=M_w2^{-i}$. If $u<1/(4\ell^4)$ then the right side of
\eqref{eq:weights} is less than one, forcing $A_{iw}=0$. Otherwise
$1+\ell^2/\sqrt u\le 1+2\ell^4$. In particular
\begin{equation}\label{eq:ratio}
 \frac{2^i A_{iw}}{M_w}\le4\ell^4,\qquad
 \frac{2^i A_{iw}}{M_w}\le1+\ell^{-18}
              \quad\text{if }M_w2^{-i}\ge\ell^{40}.
\end{equation}
Set $L=\lceil64\log\ell\rceil$. For $i\ge L$ and $1\le w\le15$,
$M_w2^{-i}\le\ell^{-49}$, so $C_i$ has no nonzero vector of weight
below 16. The same holds for $C_i^\perp$ when $\ell-i\ge L$. Applying
the first statement to $C_{i-1}$ for $i>L$ gives $D\le L$.

\subsection{Posterior mass of a prefix}

Let $p_x=\Pr(X=x\mid Y)$ and let $S=-\log p_X$ be the surprisal
of the realized word. It is the sum of $\ell$ independent one-use
surprisals of mean $H$. The true word has positive mass almost surely.
Here $P_i$ denotes the mass of the entire realized prefix of length
$i$, as distinct from the single transition in Lemma~\ref{lem:selected}.
The prefix determines a coset, so
\[
 P_i=\sum_{v\in C_i}p_{X+v}=p_X+\sum_{v\in C_i\setminus\{0\}}p_{X+v}.
\]
Simultaneously permuting the input and output coordinates preserves
their joint law and $S$. Thus for any bounded nonnegative measurable
function $g$, $\E[g(S)p_{X+v}]$ is constant on each weight class, giving
\begin{equation}\label{eq:averaged}
 \E\bigl[g(S)2^i(P_i-p_X)\bigr]
 =\sum_{w=1}^{\ell}\frac{2^i A_{iw}}{M_w}
       \sum_{|v|=w}\E[g(S)p_{X+v}].
\end{equation}
The weight fractions enter \emph{after averaging}. For a fixed output
the translated posterior masses need not be constant on a weight
class. In particular, \eqref{eq:ratio} gives
$\E[2^i(P_i-p_X)]\le4\ell^4$.

\begin{lemma}\label{lem:prefix}
Let $s=\lceil80\log\ell\rceil$. For sufficiently large $\ell$, every
$0\le i\le\ell$ and every BMS channel,
\begin{equation}\label{eq:tails}
 \begin{aligned}
 \sum_{j\le i}(1-H_j)&\le \E(i+s-S)_+ +\ell^{-12},\\
 \sum_{j>i}H_j&\le \E(S+s-i)_+ +\ell^{-12}.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
The first left side is $\E\log(2^iP_i)$. To cap the diagonal
contribution at $2^{-s}$, multiply the argument of the logarithm
by $g(S)=2^{-(i+s-S)_+}$. This separates the expectation into
$\E(i+s-S)_+$ and $\E\log(g(S)2^i P_i)$. Now $g(S)2^ip_X\le2^{-s}$.
In \eqref{eq:averaged} the contribution of
all weights with $M_w2^{-i}\ge\ell^{40}$ is at most $1+\ell^{-18}$
by \eqref{eq:ratio} and the total posterior mass bound.

The other nonzero weight classes contain at most $\ell^{41}2^i$
vectors in the whole space. For each such difference $v$,
\[
 \E[g(S)p_{X+v}\mid Y]
    =\sum_{x:p_x>0} p_x g(-\log p_x)p_{x+v}\le2^{-i-s},
\]
since $p_xg(-\log p_x)\le2^{-i-s}$ and the translated masses
sum to at most one on this support. After averaging, the first bound
of \eqref{eq:ratio} limits their contribution to $4\ell^{45}2^{-s}$.
Jensen's inequality thus bounds the remaining logarithmic term by
$\log(1+\ell^{-18}+(1+4\ell^{45})2^{-s})\le\ell^{-12}$.

For the suffix the chain rule gives $\E\log(P_i/p_X)$. Taking
$g(S)=2^{-(S+s-i)_+}$ leaves a diagonal contribution at most one
and gives $g(S)2^{S-i}\le2^{-s}$ off the diagonal. Hence
\[
 \E[g(S)P_i/p_X]\le 1+2^{-s}\E[2^i(P_i-p_X)]
                      \le 1+4\ell^4 2^{-s}.
\]
The same logarithmic estimate gives the second inequality.
\end{proof}

\subsection{Moments of the information content}

Write $S_1=-\log\Pr(X_1\mid Y_1)$ at the realized bit and put
\[
 V=V(W)=\Var(S_1),\qquad \sigma=\sqrt V,\qquad m=\min(H,1-H).
\]
For each child use $V_i=V(W_i)$, $\sigma_i=\sqrt{V_i}$ and
$m_i=\min(H_i,1-H_i)$. Uniformly over the channels,
\begin{equation}\label{eq:moments}
 H(1-H)\le V\le C m(1-\ln m),
\end{equation}
with the continuous convention at zero. For the lower bound define
\[
 g(p)=p\log^2 p+(1-p)\log^2(1-p)
\]
by continuity. Its derivative with respect to $h(p)$ on $0<p<1/2$
is $-\log(p(1-p))-2/\ln2$, decreasing in $p$. As a concave function
of $h$ it lies above its endpoint chord $g=h$, so
$V=\E g(p)-H^2\ge H(1-H)$.

For $H\le1/2$ the conditional second moment $g(p)$ is at most
$C h(p)(1-\ln h(p))$ by the limit at zero and continuity.
Averaging and using concavity gives the upper bound in this case.
For $H\ge1/2$ bound the variance by the
second moment about one. Conditionally this moment is $g(p)-2h(p)+1$,
at most $C(1-h(p))$ since both vanish quadratically at $1/2$.
In particular $\sigma\le C m^{1/4}$ on the whole interval.

\subsection{The very ends of the entropy interval}

For the rest of the proof write $b=(\ell m)^{1/4}$ and
$t=\sqrt\ell\,\sigma$, the standard deviation of $S$. We first
handle the range $0<m<\ell^{-4}$, where we claim
\begin{equation}\label{eq:endpoints}
 \sum_i (\sigma_i+m_i^{1/4})=O(L_0 b).
\end{equation}
Since $\sigma_i\le C m_i^{1/4}$ it suffices to bound the fractional
powers. Summing $m_i\le H_i$ and $m_i\le1-H_i$ separately gives
$\sum_i m_i\le\ell m$ by conservation. Thus any
$L=\lceil64\log\ell\rceil$ exceptional indices cost at most $Lb$
in the sum of fourth roots.

If $H=m$, set aside the first $L$ indices. For $i>L$ the weight bound
on $C_{i-1}$, \eqref{eq:distance} and $Z\le\sqrt m$ give
\[
 H_i\le Z_i\le\sum_{w\ge16}\binom{\ell}{w}m^{w/2}
            \le2(\ell\sqrt m)^{16}.
\]
If $1-H=m$, set aside the last $L$ indices. For each remaining $i$
use the prefix law conditional on $Y$. Its divergence in bits from
the uniform law on $\F^i$ is at most its chi-squared divergence
divided by $\ln2$, by $\ln u\le u-1$. By orthogonality of the binary
characters the latter divergence is the sum of the squares of all
nonconstant conditional character means. Indeed the characters form an
orthonormal basis under the uniform measure and the constant coefficient
of the density is one. A nonzero character corresponds to a distinct
nonzero vector of $C_i^\perp$. Its mean is a product of signed posterior
biases over the support. Thus its mean square after averaging over $Y$
is $(\E d^2)^w$ for weight $w$. By \eqref{eq:standard},
\[
 1-H_i\le\sum_{j\le i}(1-H_j)
 \le\frac1{\ln2}\sum_{w\ge16}\binom{\ell}{w}(2m)^w
 \le\frac2{\ln2}(2\ell m)^{16}.
\]
Both final inequalities use geometric series. Taking fourth roots,
summing over at most $\ell$ indices and dividing by $b$ costs at most
$C\ell^{19/4}m^{7/4}$ and $C\ell^{19/4}m^{15/4}$, respectively.
Both vanish uniformly, proving \eqref{eq:endpoints}.

\subsection{Locating the transition}

Suppose now that $m\ge\ell^{-4}$. Write $a=\ell H$ and recall
$t=\sqrt\ell\,\sigma>0$ and $b=(\ell m)^{1/4}$. We need three
estimates. The first locates the transition, the second controls
fractional powers, and the third gives a normal approximation in
summed tail error. Localization alone cannot recover $G$, since
the window is wider than the transition by a growing factor.

\begin{lemma}\label{lem:window}
There is an absolute $K$ such that for
$R=K(t\sqrt{L_0}+L_0^2)$ and $\mathcal D=\{1\le i\le\ell:|i-a|\le R\}$,
\begin{align}
 \sum_{i\notin\mathcal D}m_i &\le C\ell^{-12},\label{eq:window}\\
 \sum_{i=1}^{\ell}m_i^{1/4}&\le C(t+L_0),\label{eq:rough}\\
 \sum_{i=1}^\ell\left|\Pr(S\ge i)-
          \Phi\left(\frac{a-i}{t}\right)\right|&\le C L_0^2 .
          \label{eq:normal}
\end{align}
\end{lemma}

\begin{proof}
Let $X=S_1-H$. A binary posterior gives $\Pr(S_1>z)\le2^{1-z}$,
by summing at most two masses below $2^{-z}$ for each observation.
Consequently
\[
 \E|X|^3\le C L_0 V,\qquad
 \E\exp(uX)\le\exp(Cu^2V)\quad(|u|\le 1/L_0)
\]
for all sufficiently large $\ell$. Indeed on $|X|\le100L_0$ bound
$|X|^3$ by $100L_0 X^2$ and $X^2\exp(|X|/L_0)$ by $e^{100}X^2$.
Since $X\ge-1$, only the upper tail remains. Integrating the
bound $2^{1-z}$ against the derivatives of $z^3$ and
$z^2\exp(z/L_0)$ above $100L_0$, including the boundary terms,
costs $O(\ell^{-20})$. This is absorbed by $V\ge m/2$.
The centered exponential has zero mean linear term and a remainder
bounded by $u^2X^2\exp(|uX|)$.

Independence and the exponential bound with
$|u|=\min\{r/(2Ct^2),1/L_0\}$ give
\[
 \Pr(|S-a|\ge r)\le 2\exp\{-c_1\min(r^2/t^2,r/L_0)\}
\]
for an absolute $c_1>0$. In \eqref{eq:tails} cut at the last index
to the left of $\mathcal D$ and just before the first index to its
right, omitting empty sides. Rounding and the shift cost at most
$1+s\le R/2$. Each positive part is bounded by
$|S-a|\ind_{\{|S-a|\ge R/2\}}$, whose expectation is at most
$t\Pr(|S-a|\ge R/2)^{1/2}$ by Cauchy--Schwarz. Since
$t=O(\sqrt\ell)$, taking $K$ large gives \eqref{eq:window}.

For \eqref{eq:rough} write $B_*=t+L_0$. For $r\ge C_0 B_*$ with
$C_0$ sufficiently large, both $r^2/t^2$ and $r/L_0$ dominate
$r/B_*$. The same argument at radius $r$ bounds the sum of $m_i$
over $r<|i-a|\le2r$ by
$C B_*\exp(-c_2 r/B_*)+C\ell^{-12}$ for some absolute $c_2>0$.
By H\"older's inequality the sum of fourth roots there is at most
\[
 C r^{3/4}\bigl(B_*^{1/4}\exp(-c_2 r/(4B_*))+\ell^{-3}\bigr).
\]
Sum over $r=2^j C_0 B_*$ up to $\ell$. The exponential terms sum
to $O(B_*)$ and the remaining terms to $O(\ell^{-9/4})$.
The central interval has only $O(B_*)$ indices, proving \eqref{eq:rough}.

For \eqref{eq:normal} let $\psi$ be any 1-Lipschitz function and
replace the centered summands in $S-a$ successively by independent
$N(0,V)$ variables. The first replacement costs at most $2\sigma$
in expectation. When $j\ge1$ normals are already present, average
$\psi$ over their sum. The resulting third derivative is bounded
in absolute value by $C/(jV)$, since the derivative of $\psi$ is
bounded almost everywhere and the second derivative of the Gaussian
density has $L^1$ norm $C/(jV)$ by scaling. Conditional on the
unreplaced summands other than the current one, independence and
matching means and variances cancel the Taylor terms through degree
two. The remainder costs at most
$C(\E|X|^3+\sigma^3)/(jV)\le C L_0/j$.
Summing the harmonic series gives an $O(L_0^2)$ difference between
expectations under $S$ and $N(a,t^2)$.

Take $\epsilon_i$ to be the signs of the tail differences in
\eqref{eq:normal}, with sign zero allowed. The difference of
expectations of $\sum_i\epsilon_i\ind_{\{z\ge i\}}$ is the desired
sum. Its linear interpolant at the integers, extended constantly
outside $[0,\ell]$, is 1-Lipschitz and differs from the step
function by at most one. Thus interpolation costs at most two in
total, even when $S$ has atoms at the thresholds.
\end{proof}

\section{The central profile and its variance}\label{sec:central}

For two independent binary inputs with side information, \Ar{}
\cite{ArikanV} proved that the binary polar transform cannot increase
the sum of their varentropies. Here we need the sum of
\emph{standard deviations} for a large
kernel. The transition width depends on the parent variance $V(W)$.
For example, a BEC of entropy $H$ has
$V=H(1-H)$, whereas a binary symmetric channel of the same interior
entropy has strictly larger variance by the strict chord inequality
for $g$ in Section~\ref{sec:flag}. Thus the individual entropies
$H_i$ alone do not determine the potential at the next level. We will
bound the total excess over $H_i(1-H_i)$ across all children.

\subsection{Conditioning on the realized information content}

We introduce the cut $J=\min(\ell,\lfloor S\rfloor)$ only for the
proof. The decoder has no access to it.
On a bin $J=j$ of positive probability let
$H_i^{(j)}=H(U_i\mid U_{<i},Y,J=j)$. For $1\le i\le\ell$, capping
preserves $q_i=\Pr(J\ge i)=\Pr(S\ge i)$. Here $q_i$ denotes the
tail of the realized word surprisal. It agrees with the binomial tail of
Section~\ref{sec:converse} on the BEC but can differ elsewhere.
The estimate below averages over bins.

\begin{lemma}\label{lem:bin}
For the fixed flag from \eqref{eq:weights}, uniformly over BMS channels,
\begin{align}
 \E\left[\sum_{i\le J}(1-H_i^{(J)})+\sum_{i>J}H_i^{(J)}\right]
     &=O(\log\ell),\label{eq:step}\\
 \sum_{i=1}^{\ell}|H_i-q_i|&=O(\log\ell).\label{eq:profile}
\end{align}
\end{lemma}

\begin{proof}
Let $\pi_j=\Pr(J=j\mid Y)$. On $J=j$, the mass at the true
prefix of length $j$ after conditioning on the bin is at most
$P_j/\pi_j$. Indeed the numerator now includes only words in that
bin. By the chain rule the expected prefix deficit in
\eqref{eq:step} is therefore at most
\[
 \E\log(2^JP_J)+H(J\mid Y).
\]
We have $2^Jp_X\le1$, including in the overflow bin. To control
the other words, drop the indicator of $J=j$ in each nonnegative
summand and use \eqref{eq:averaged}. This gives
\[
 \E[2^J(P_J-p_X)]
 \le\sum_{j=0}^{\ell}\E[2^j(P_j-p_X)]\le4(\ell+1)\ell^4.
\]
Jensen's inequality and $H(J\mid Y)\le\log(\ell+1)$ prove the required
prefix estimate.

For $j<\ell$, the realized full-word posterior given $Y,J$ has mass
$p_X/\pi_J\ge p_X$. Its information content on this bin is below
$j+1$. Thus the conditional entropy of all of $U$ on the bin is at
most $j+1$. Subtracting the prefix entropy bounds the suffix entropy
by one plus the prefix deficit. The overflow bin $j=\ell$ has no
suffix. This proves \eqref{eq:step}.

The left side of \eqref{eq:step} is the sum over $i$ of
$\E|H_i^{(J)}-\ind_{\{i\le J\}}|$. Forgetting the bin increases
each entropy relative to its average over bins. The increases sum to
\[
 \sum_i (H_i-\E H_i^{(J)})=I(U;J\mid Y)=H(J\mid Y),
\]
because $A$ is invertible and $J$ is determined by $X,Y$.
Since $q_i=\E\ind_{\{i\le J\}}$, taking expectations before
the absolute value and using the triangle inequality proves
\eqref{eq:profile}. No reordering of the $H_i$ is involved.
\end{proof}

\subsection{Varentropy of the children}

The excess $V_i-H_i(1-H_i)$ is the expectation of $g-h$ at the
posterior of bit $i$. This difference vanishes both at a fair bit
and at a determined bit. Near $1/2$ a squared distance suffices,
while near zero and one we need an entropy bound.

\begin{lemma}[Total excess varentropy]\label{lem:variance}
For the same flag, uniformly over BMS channels,
\begin{equation}\label{eq:defect}
 0\le \sum_{i=1}^\ell\bigl(V_i-H_i(1-H_i)\bigr)=O(L_0^2).
\end{equation}
\end{lemma}

\begin{proof}
Write $p_i,p_i'$ for the posterior probabilities of $U_i=1$ given
$(U_{<i},Y)$ and $(U_{<i},Y,J)$, without folding. The conditional
mean of $p_i'$ given the coarser observations equals $p_i$, so at
$p_i=0,1$ the two agree almost surely. Using $h''\le-4/\ln2$ in
the interior and the bin entropy identity above gives
\[
 \frac2{\ln2}\sum_i\E(p_i-p_i')^2
 \le\sum_i\E[h(p_i)-h(p_i')]=H(J\mid Y).
\]
For the prefix, split $p_i-1/2$ at $p_i'$ and bound the square
by twice the sum of the two squares. The first is controlled even
without the prefix restriction. For the second use
$(p_i'-1/2)^2\le C(1-h(p_i'))$ and \eqref{eq:step}. Thus
\[
 \sum_i\E[\ind_{\{i\le J\}}(p_i-1/2)^2]=O(L_0).
\]

To handle the endpoints let $E_i=\{|p_i-1/2|\ge1/4\}$. The last
estimate gives $\sum_i\Pr(E_i,\ i\le J)=O(L_0)$. The event $E_i$
is measurable before revealing $J$. Thus for binary relative entropy
$D_2$ in bits,
\begin{align*}
 \sum_i\E[\ind_{E_i}h(p_i)]
 &=\sum_i\E\bigl[\ind_{E_i}\{h(p_i')+D_2(p_i'\Vert p_i)\}\bigr]\\
 &\le \sum_i\Pr(E_i,\ i\le J)
     +\sum_i\E[\ind_{\{i>J\}}h(p_i')]+H(J\mid Y)
 =O(L_0).
\end{align*}
Indeed $h(p_i')+D_2(p_i'\Vert p_i)$ is the cross entropy of the
finer posterior relative to the coarser one. A symbol of zero coarse
posterior mass has zero finer posterior mass almost surely and
contributes zero. Its conditional expectation given
$(U_{<i},Y)$ is $h(p_i)$ because $\E[p_i'\mid U_{<i},Y]=p_i$.
The indicator of $E_i$ may be taken outside that expectation,
whereas the indicator of $i\le J$ need not be measurable there.
We therefore split at $J$ only after the equality. The nonnegative
divergences sum in expectation to $H(J\mid Y)$, and
\eqref{eq:step} controls the suffix.

Off $E_i$, Taylor expansion bounds $g-h$ by $C(p_i-1/2)^2$.
The prefix square was controlled above. For $i>J$ off $E_i$,
either $|p_i-p_i'|\ge1/8$ or $h(p_i')\ge h(1/8)$. The first
event costs $O(L_0)$ in summed probability by the squared change
bound, and the second by \eqref{eq:step}. On $E_i$, with
$u=\min(p_i,1-p_i)$, we use
\[
 0\le (g-h)(p_i)\le C u(1+\ln^2 u)
    \le C L_0 h(p_i)+C\ell^{-2},
\]
where the value at zero is interpreted by continuity. For
$0<u\le\ell^{-3}$, monotonicity bounds $u(1+\ln^2u)$ by
$\ell^{-3}(1+9L_0^2)=O(\ell^{-2})$. Above that cutoff,
$|\ln u|\le3L_0$ and $h(u)\ge u\log(1/u)$. Thus the endpoint
entropy cost $O(L_0)$ contributes $O(L_0^2)$ and the additive
errors total $O(\ell^{-1})$. This proves \eqref{eq:defect}.
\end{proof}

\subsection{Matching the Gaussian constant}

The following two estimates collect the errors in a form that
can be iterated. Recall $t=\sqrt\ell\,\sigma$ and $b=(\ell m)^{1/4}$.
\begin{proposition}\label{prop:profile}
Uniformly over BMS channels the chosen flag satisfies
\begin{align}
 \sum_i \sigma_i &\le Gt+C L_0^{3/2} b,\label{eq:sd}\\
 \sum_i m_i^{1/4} &\le C(t+L_0^{3/2} b).\label{eq:quarter}
\end{align}
\end{proposition}

\begin{proof}
At $m=0$ conservation forces every child to be trivial.
For $0<m<\ell^{-4}$ use
\eqref{eq:endpoints}. Otherwise $b\ge\ell^{-3/4}$ and
$t\le C b^2\sqrt{L_0}$ by \eqref{eq:moments}. Outside the window
of Lemma~\ref{lem:window}, the two sums together cost at most
\[
 C\sum_{i\notin\mathcal D}m_i^{1/4}
 \le C\ell^{3/4}(C\ell^{-12})^{1/4}=O(\ell^{-9/4}).
\]

This cost is absorbed by $L_0^{3/2}b$. If $b\le\sqrt{L_0}$,
then $t\le C b^2\sqrt{L_0}$ gives $|\mathcal D|=O(L_0^2)$.
By $\sigma_i\le C m_i^{1/4}$, H\"older's inequality and conservation,
\[
 \sum_{i\in\mathcal D}(\sigma_i+m_i^{1/4})
 \le C|\mathcal D|^{3/4}\Bigl(\sum_i m_i\Bigr)^{1/4}
 \le C L_0^{3/2}b.
\]
This proves both bounds in this range.

For $b>\sqrt{L_0}$, \eqref{eq:rough} gives \eqref{eq:quarter}.
Put $p_i^*=\Phi((a-i)/t)$ and $w(u)=u(1-u)$. Equations
\eqref{eq:normal} and \eqref{eq:profile} give the first estimate
below. For the second, \eqref{eq:moments} gives $V_i-w(H_i)\ge0$
for each $i$. We can therefore use \eqref{eq:defect} to bound the
sum of their absolute values and then apply $|w'|\le1$. Thus
\[
 \sum_i|H_i-p_i^*|=O(L_0^2),\qquad
 \sum_i|V_i-w(p_i^*)|=O(L_0^2).
\]
Here $R=K(t\sqrt{L_0}+L_0^2)\le C b^2 L_0$. Replacing $\sigma_i$
on the window by $\sqrt{w(p_i^*)}$ costs at most
$C\sqrt{R L_0^2}\le C bL_0^{3/2}$ in total, by
$|\sqrt u-\sqrt v|\le\sqrt{|u-v|}$ and Cauchy--Schwarz.
Extending the nonnegative Gaussian sum to the entire integer lattice
bounds it by $tG+1$, since the integrand in \eqref{eq:G} has total
variation one. The additive one is absorbed by $C bL_0^{3/2}$.
This proves \eqref{eq:sd}.
\end{proof}

The coefficient $G$ in \eqref{eq:sd} is sharp in the interior.
When $m$ stays bounded away from zero, $t$ is comparable to
$\sqrt\ell$ and the window contains a growing number of standard
deviations on either side of its center. The square-root replacement
cost is $o(t)$, so $\sum_i\sigma_i/t\to G$. The same profile also
controls smaller fractional powers. For example, for $\alpha=1/10$,
\[
 \frac1t\sum_i m_i^\alpha\longrightarrow
 \int_{\R}\min(\Phi(z),1-\Phi(z))^\alpha\,dz .
\]
Indeed the replacement error in the unnormalized sum on the window
is $O(R^{1-\alpha}L_0^{2\alpha})=o(t)$ by H\"older's inequality.
Outside it, \eqref{eq:window} gives $O(\ell^{1-13\alpha})$.
The normalized Gaussian sums converge by unimodality and integrability.

\subsection{A uniform contraction}

The factor $b=(\ell m)^{1/4}$ in the error of \eqref{eq:sd}
dictates the fourth root in our correction. To absorb this error
after multiplying the parent potential by $\sqrt\ell$, set
\[
 \eta=A_*\ell^{-1/4} L_0^{3/2},\qquad F(W)=\sigma+\eta m^{1/4}.
\]
By Proposition~\ref{prop:profile},
\[
 \sum_i F(W_i)\le (G+C\eta)t+C(1+\eta)L_0^{3/2} b,
 \qquad \sqrt\ell F(W)=t+A_* L_0^{3/2} b.
\]
Fix $C$ in these estimates and choose $A_*$ so that $GA_*>2C$.
Then take $\ell$ large enough that $\eta\le1$. A common absolute
constant in $\delta_\ell$ covers both $C\eta$ and the error in
the converse. It follows that
\begin{equation}\label{eq:contract}
 TF\le (G+\delta_\ell)\ell^{-1/2} F .
\end{equation}
By \eqref{eq:moments} the potential is bounded and dominates
$\sqrt{H(1-H)}$. Since $Z^2\le H\le Z$, it is uniformly positive
on compact interior $Z$ intervals. Near $Z=1$ we have $m=I$, so
$F\ge\eta I^{1/4}$. Also $D/\ell\le L/\ell=o(\ell^{-1/2})$.
Lemma~\ref{lem:upper} gives the upper bound of
Theorem~\ref{thm:large} for every flag satisfying \eqref{eq:weights}
and its dual counterpart. The event defining those flags is
independent of the choice of channel.

For each fixed $A,W$ to which a bound applies, its numerical value
is independent of $e$. It therefore passes to $\mumin$ by
\eqref{eq:def}, without a common starting depth as $e\downarrow0$.
For either error criterion the lower bound holds for every matrix
and the same $A_\ell$ gives the upper bound for every channel.
Thus the pointwise infimum and the minimax value lie between the
same two numbers, without interchanging the infimum and supremum.

Finally, near $z=G$,
\[
 \frac{d}{dz}\frac{\ln\ell}{\tfrac12\ln\ell-\ln z}
 =\frac{\ln\ell}{z(\tfrac12\ln\ell-\ln z)^2}
 =O(1/\ln\ell).
\]
Replacing $G\pm\delta_\ell$ by $G$ therefore costs
$O(\ell^{-1/4}\sqrt{\ln\ell})$. Expanding
$2/(1-2\ln G/\ln\ell)$ gives the first correction in
\eqref{eq:minimax}.

\section{Scope of the results}

For \Ar's transform the exact exponent and its possible dependence
on the channel remain open here. For large orders we identify the
first correction to two when one ordered binary kernel is repeated
under ordinary SC. Sampling gives a suitable matrix with high
probability, but checking its weight conditions directly can require
enumerating exponentially many words. We give neither a minimum
order for a prescribed accuracy nor an efficient rule for finding the
channel-specific information sets. The expansion does not address
kernels that vary within the tree or list decoding.

The integer checks in \id{verify.py} establish the finite
inequalities in Sections~\ref{sec:one}--\ref{sec:cells}. The proofs
there extend them to every admissible state, and
Section~\ref{sec:transfer} converts them to SC rate bounds.
The separate enumeration through dimension four tests
\eqref{eq:majorization} on the BEC at erasure probability $1/2$,
individual vector incidences and aggregate ordered-pair counts.
These tests are diagnostic. The fixed-pair probabilities follow
from invariance in Section~\ref{sec:flag}. The large-kernel proof
uses no numerical certificate. Proposition~\ref{prop:profile}
applied to the corrected potential gives \eqref{eq:contract}.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}